\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Zl}[1]{\Z_{(#1)}}
\newcommand{\bt}[1]{\tbinom{#1}{2}}
\DeclareMathOperator{\Aut}{Aut}

\numberwithin{equation}{section}

\title[A class-two brace group that is not an adjoint group]{A nilpotent group of class two that is the multiplicative group of a left brace but not the adjoint group of a radical ring}

\author{Claude (Opus~5.5), on prompts by A.~CAranti}
\thanks{Claude is an AI model developed by Anthropic. This paper is posted by A.~Caranti; see the section \emph{Provenance} at the end.}

\date{2 December 2026}


\address[A.~Caranti] {Dipartimento di Matematica\\
  Universit\`a degli Studi di Trento\\
  via Sommarive 14\\
  I-38123 Trento\\
  Italy} 

\email{andrea.caranti@unitn.it} 

\urladdr{https://caranti.maths.unitn.it/}

\begin{document}

\begin{abstract}
We construct torsion-free nilpotent groups of class two and Hirsch
length three which are multiplicative groups of left braces, but are
not isomorphic to the adjoint group of any radical ring, that is, are
not multiplicative groups of two-sided braces. This answers in the
negative the question whether every nilpotent group of class two is
the adjoint group of a radical ring, recorded as open by Ced\'o,
Jespers and Okni\'nski, and Problem~33 in Vendramin's list of problems
on skew braces. The left braces are $\lambda$-homomorphic in the sense
of Bardakov, Neshchadim and Yadav. The obstruction to a ring structure
is $2$-adic, as in the counterexample of Hales and Passi to a
conjecture of Ault and Watters; a result of Amberg and Dickenschied
reduces the case of an arbitrary radical ring to that of a ring $R$
with $R^3=0$. The same reduction shows that the group of Hales and
Passi is not the adjoint group of any radical ring, which answers a
question they asked. 
\end{abstract}

\ \vspace{-1.2cm}

\maketitle

\thispagestyle{empty}

\section{Introduction}

Braces were introduced by Rump~\cite{Rum07} as a generalisation of Jacobson radical rings, in order to study the involutive non-degenerate set-theoretic solutions of the Yang--Baxter equation, whose study was proposed by Drinfeld~\cite{Dri92} and initiated in~\cite{ESS99, GIVdB98}. We use the equivalent formulation of Ced\'o, Jespers and Okni\'nski~\cite{CJO14}: a \emph{left brace} is a set $A$ with two binary operations $+$ and $\circ$ such that $(A,+)$ is an abelian group, $(A,\circ)$ is a group, and
\[
a\circ(b+c)+a=a\circ b+a\circ c\qquad(a,b,c\in A).
\]
The group $(A,\circ)$ is the \emph{multiplicative group} of the brace. A left brace which also satisfies the corresponding right-hand identity is a \emph{two-sided brace}. If $R$ is a radical ring, then $(R,+,\circ)$ with $a\circ b=a+b+ab$ is a two-sided brace, and every two-sided brace arises in this way from a unique radical ring~\cite{Rum07} (see also~\cite{CJO14}). The group $(R,\circ)$ is the \emph{adjoint group}, or \emph{circle group}, of $R$. Hence the multiplicative groups of two-sided braces are precisely the adjoint groups of radical rings.

Which groups are multiplicative groups of left braces is a basic question of the theory. Bachiller~\cite{Bac16}, improving an argument of Rump, found a finite $p$-group which is not the multiplicative group of any left brace. For nilpotent groups of class two the following two questions are Problems~32 and~33 in Vendramin's list~\cite{Ven19}; as stated there, they also appear in Ced\'o's survey~\cite{Ced18}.

\begin{question}[{\cite[Problems~32 and~33]{Ven19}}]\label{q:VC}
Is every nilpotent group of class two
\begin{enumerate}
\item the multiplicative group of a left brace?
\item the multiplicative group of a two-sided brace?
\end{enumerate}
\end{question}

Equivalently, Question~\ref{q:VC}(2) asks whether every nilpotent group of class two is the adjoint group of a radical ring; Ced\'o, Jespers and Okni\'nski record this as an open problem in~\cite[\S 9]{CJO14}. The question goes back to Ault and Watters~\cite{AW73}. Kruse~\cite{Kru70} had given necessary conditions for a finite nilpotent group to be a circle group, and Kaloujnine~\cite{Kal55} had shown that a large class of nilpotent groups of class two are circle groups (see~\cite{AW73}). Ault and Watters gave a necessary and sufficient condition for a nilpotent group of class two to be the circle group of a nilpotent ring of index three, that is, of a ring $R$ with $R^3=0\ne R^2$~\cite[Theorem~1]{AW73}, and deduced that every finite nilpotent group of class two is such a circle group~\cite[Theorem~2]{AW73}. They conjectured that every nilpotent group of class two is the circle group of a nilpotent ring of index three, and proved this when $G/Z(G)$ is a direct product of cyclic groups, when $G/Z(G)$ is a torsion group, and when every element of $Z(G)$ has a unique square root~\cite[pp.~51--52]{AW73}. In particular every finitely generated nilpotent group of class two is the adjoint group of a ring $R$ with $R^3=0$ (see also~\cite[\S\S2 and~4]{HP78}). Hales and Passi~\cite{HP78} reformulated the question in terms of the second augmentation quotient of the integral group ring; their criterion~\cite[Theorem~5]{HP78} is essentially equivalent to that of Ault and Watters~\cite[Remark~1 on p.~263]{HP78}, and they refer also to Neroslavski\u{\i}~\cite{Ner71}. They showed that a nilpotent group $G$ of class two is the circle group of a nilpotent ring of index three if $G/G'$ is a direct sum of cyclic groups, is divisible, is torsion, or is torsion-free and completely decomposable~\cite[Corollary on p.~263]{HP78}. They also constructed a counterexample to the conjecture of Ault and Watters~\cite[\S\S3--4]{HP78}: a nilpotent group $G_{HP}$ of class two, with $G_{HP}/G_{HP}'$ an indecomposable torsion-free group of rank two, which is not the circle group of a nilpotent ring of index three~\cite[Theorem~6]{HP78}. They remarked that they did not know whether $G_{HP}$ is the circle group of a nilpotent ring of larger index, or of any radical ring~\cite[p.~264]{HP78}; this question is also recorded as open in~\cite[\S 9]{CJO14}.

In this paper we show that Question~\ref{q:VC}(2) has a negative answer, by groups for which Question~\ref{q:VC}(1) has a positive answer.

\begin{theorem}\label{thm:main}
There exist $2^{\aleph_0}$ pairwise non-isomorphic torsion-free nilpotent groups $G$ of class two and Hirsch length three with the following properties.
\begin{enumerate}
\item $G$ is the multiplicative group of a left brace.
\item $G$ is not isomorphic to the adjoint group of any radical ring; equivalently, $G$ is not the multiplicative group of any two-sided brace.
\end{enumerate}
\end{theorem}

The groups $G$ are not finitely generated, as they must be by the result of Ault and Watters quoted above. The method of proof of Theorem~\ref{thm:main}(2) also answers the question of Hales and Passi.

\begin{corollary}\label{cor:HPintro}
The group $G_{HP}$ of Hales and Passi is not isomorphic to the adjoint group of any radical ring.
\end{corollary}

The left brace in Theorem~\ref{thm:main} is defined on a subgroup $B$ of $\Q^3$ of rank three, determined by local conditions at an infinite set $P$ of odd primes (Section~\ref{sec:brace}). Its $\lambda$-map is $a\mapsto\varphi^{a_1}$, where $\varphi$ is a unipotent automorphism of $\Q^3$ and $a_1$ is the first coordinate of $a$; since $a_1$ ranges over a subgroup of $\Q$, binomial coefficients $\bt{a_1}$ enter. The map $a\mapsto\varphi^{a_1}$ is a homomorphism from the additive group, so the brace is $\lambda$-homomorphic in the sense of Bardakov, Neshchadim and Yadav~\cite{BNY22}, and for $P=\emptyset$ it is, up to a change of basis, one of the braces on free abelian groups constructed in~\cite[Section~4]{BNY22}. In Section~\ref{sec:group} we determine the multiplicative group $G$. In Section~\ref{sec:index3} we show that $G$ is not the adjoint group of a ring $R$ with $R^3=0$. The argument follows the proof of~\cite[Theorem~4]{HP78}: height conditions at infinitely many primes force a putative ring multiplication to be half the commutator map, which is impossible $2$-adically. In Section~\ref{sec:radical} we use a theorem of Amberg and Dickenschied~\cite{AD95} to show that a radical ring whose adjoint group is torsion-free of finite Hirsch length $h$ is a nilpotent ring whose additive group is torsion-free of rank $h$. For $h=3$ and class two this forces $R^3=0$, so that $G$ is not the adjoint group of any radical ring (Theorem~\ref{thm:B}). The same reduction applies to every torsion-free nilpotent group of class two and Hirsch length three (Corollary~\ref{cor:h3}), and in particular to $G_{HP}$ (Corollary~\ref{cor:HP}). Section~\ref{sec:final} completes the proof of Theorem~\ref{thm:main} and lists some questions.

\section{Notation and preliminaries}\label{sec:prelim}

For a prime $\ell$ let $\Zl\ell=\{x\in\Q:\ x=m/n \text{ with } m,n\in\Z,\ \ell\nmid n\}$ be the localisation of $\Z$ at $\ell$. For $t\in\Q$ we write $\bt t=t(t-1)/2$. If $t\in\Zl\ell$, then $\bt t\in\Zl\ell$; for $\ell=2$ this holds because $t(t-1)\in2\Zl2$. We have
\begin{equation}\label{eq:binom}
\binom{s+t}{2}=\binom s2+\binom t2+st\qquad(s,t\in\Q).
\end{equation}

Commutators in a group are $[x,y]=x^{-1}y^{-1}xy$.

Following~\cite{AD95}, a group has \emph{finite torsion-free rank} if it has a finite series whose factors are periodic or infinite cyclic; the number of infinite cyclic factors in such a series is an invariant, the \emph{torsion-free rank} $r_0(G)$. For a torsion-free abelian group $A$, $r_0(A)=\dim_\Q(A\otimes\Q)$; the invariant $r_0$ is additive on extensions. For a torsion-free nilpotent group, $r_0$ is the Hirsch length, and we use the two terms interchangeably.

Rings are associative, not necessarily unital. For a ring $R$ we write $R^1=\Z\oplus R$ for its unitisation. The ring $R$ is radical if and only if $(R,\circ)$, with $a\circ b=a+b+ab$, is a group; then $a\mapsto 1+a$ is an isomorphism of $(R,\circ)$ onto the subgroup $1+R$ of the group of units of $R^1$. A ring with $R^n=0$ is radical. We use the following computation repeatedly: if $R^3=0$, then in $R^1$
\begin{equation}\label{eq:ringcomm}
[1+a,1+b]=(1-a+a^2)(1-b+b^2)(1+a)(1+b)=1+ab-ba\qquad(a,b\in R).
\end{equation}

\section{The brace}\label{sec:brace}

Fix an \emph{infinite} set $P$ of odd primes. Put
\[
B=B_P=\Bigl\{(x,y,z)\in\Q^3:\
\begin{array}{l}
px,\ p^2y-x,\ p^3z-py\in\Zl p\ \text{ for all } p\in P,\\[2pt]
x,\ y,\ z\in\Zl\ell\ \text{ for all primes } \ell\notin P
\end{array}\Bigr\}.
\]
The conditions are $\Z$-linear, so $B$ is a subgroup of $\Q^3$ containing $\Z^3$, of rank three.

\begin{remark}
For $p\in P$ the $\Q$-linear map $(x,y,z)\mapsto(px,\,p^2y-x,\,p^3z-py)$ sends $(\frac1p,\frac1{p^3},\frac1{p^5})$, $(0,\frac1{p^2},\frac1{p^4})$ and $(0,0,\frac1{p^3})$ to the standard basis vectors. From this one sees that
$B=\Z^3+\sum_{p\in P}\bigl(\Z(\tfrac1p,\tfrac1{p^3},\tfrac1{p^5})+\Z(0,\tfrac1{p^2},\tfrac1{p^4})+\Z(0,0,\tfrac1{p^3})\bigr)$.
We shall not use this description.
\end{remark}

Let $N$ be the nilpotent endomorphism $N(x,y,z)=(0,x,y)$ of $\Q^3$, and for $t\in\Q$ let
\[
\varphi^t=(1+N)^t=1+tN+\tbinom t2N^2,\qquad
\varphi^t(x,y,z)=\bigl(x,\ y+tx,\ z+ty+\tbinom t2x\bigr).
\]
By~\eqref{eq:binom}, $\varphi^s\varphi^t=\varphi^{s+t}$ for $s,t\in\Q$, and $\varphi^0=1$. Each $\varphi^t$ preserves the first coordinate.

Let $T=\{t\in\Q:\ pt\in\Zl p\ (p\in P),\ t\in\Zl\ell\ (\ell\notin P)\}$. The first coordinate of every element of $B$ lies in $T$.

\begin{lemma}\label{lem:closed}
For every $t\in T$ we have $\varphi^t(B)=B$.
\end{lemma}

\begin{proof}
Since $T=-T$ and $\varphi^{-t}=(\varphi^t)^{-1}$, it suffices to show $\varphi^t(B)\subseteq B$. Let $b=(b_1,b_2,b_3)\in B$. As $B$ is a group, it suffices to show that
\[
d=\varphi^t(b)-b=\bigl(0,\ tb_1,\ tb_2+\tbinom t2b_1\bigr)
\]
lies in $B$. For a prime $\ell\notin P$ we have $t,b_1,b_2\in\Zl\ell$, hence also $\bt t\in\Zl\ell$ (see Section~\ref{sec:prelim}), and all coordinates of $d$ lie in $\Zl\ell$. Let $p\in P$, and put $\tau=pt$, $\beta=pb_1$ and $\gamma=p^2b_2-b_1$; these lie in $\Zl p$, and $b_2=\gamma/p^2+\beta/p^3$. The first condition at $p$ holds trivially for $d$. For the second, $p^2\cdot tb_1-0=\tau\beta\in\Zl p$. For the third,
\[
p^3\Bigl(tb_2+\tbinom t2b_1\Bigr)-p\,tb_1
=\Bigl(\tau\gamma+\frac{\tau\beta}{p}\Bigr)+\frac{\tau(\tau-p)\beta}{2}-\frac{\tau\beta}{p}
=\tau\gamma+\frac{\tau(\tau-p)\beta}{2},
\]
which lies in $\Zl p$ because $p$ is odd.
\end{proof}

For $a=(a_1,a_2,a_3)\in B$ define $\lambda_a=\varphi^{a_1}$, an automorphism of $(B,+)$ by Lemma~\ref{lem:closed}, and
\[
a\circ b=a+\varphi^{a_1}(b)\qquad(a,b\in B).
\]

\begin{proposition}\label{prop:brace}
$(B,+,\circ)$ is a left brace with $\lambda$-map $a\mapsto\lambda_a=\varphi^{a_1}$. The map $a\mapsto\lambda_a$ is a homomorphism from $(B,+)$ to $\Aut(B,+)$.
\end{proposition}

\begin{proof}
Since $\varphi^{a_1}$ preserves first coordinates, the first coordinate of $a\circ b$ is $a_1+b_1$. Hence
\[
(a\circ b)\circ c=a+\varphi^{a_1}(b)+\varphi^{a_1+b_1}(c)=a+\varphi^{a_1}\bigl(b+\varphi^{b_1}(c)\bigr)=a\circ(b\circ c).
\]
The zero vector is a neutral element, and $-\varphi^{-a_1}(a)\in B$ is an inverse of $a$; so $(B,\circ)$ is a group. Since $\varphi^{a_1}$ is additive, $a\circ(b+c)+a=a\circ b+a\circ c$. Finally $\lambda_{a+b}=\varphi^{a_1+b_1}=\lambda_a\lambda_b$.
\end{proof}

Thus $(B,+,\circ)$ is a $\lambda$-homomorphic brace in the sense of~\cite[Definition~2.2]{BNY22} (where skew braces, introduced in~\cite{GV17}, are considered), and Proposition~\ref{prop:brace} is a special case of~\cite[Theorem~2.3]{BNY22}: the condition there amounts to $\varphi^t(b)-b\in\ker\lambda$, which holds because $\varphi^t(b)-b$ has first coordinate $0$.

\section{The multiplicative group}\label{sec:group}

Let $G=G_P=(B,\circ)$. Define $u\colon B\to\Q^2$ by
\[
u(a)=\bigl(a_1,\ a_2-\tbinom{a_1}{2}\bigr),
\]
and put
\begin{align*}
W&=W_P=\{w\in\Q:\ p^3w\in\Zl p\ (p\in P),\ w\in\Zl\ell\ (\ell\notin P)\},\\
U&=U_P=\{(x,y)\in\Q^2:\ px,\ p^2y-x\in\Zl p\ (p\in P),\ x,y\in\Zl\ell\ (\ell\notin P)\}.
\end{align*}
Let $f_1=(1,0)$, $f_2=(0,1)$ and, for $p\in P$, $g_p=(1/p,1/p^3)$.

\begin{proposition}\label{prop:G}
The following hold.
\begin{enumerate}
\item The map $u$ is a homomorphism from $G$ onto $(U,+)$, with kernel $Z=\{(0,0,w):w\in W\}$.
\item For $a,b\in B$ we have $[a,b]=\bigl(0,0,\det(u(a),u(b))\bigr)$, where the commutator is taken in $G$.
\item $Z(G)=G'=Z\cong W$ and $G/G'\cong U$. In particular, $G$ is a torsion-free nilpotent group of class two and Hirsch length three.
\item $f_1,f_2$ and $g_p$ $(p\in P)$ lie in $U$, and $p^3g_p=p^2f_1+f_2$. Moreover $W\subseteq\Zl2$, and $W\subseteq p^{-3}\Zl p$ for $p\in P$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) We have $a\circ b=\bigl(a_1+b_1,\ a_2+b_2+a_1b_1,\ a_3+b_3+a_1b_2+\bt{a_1}b_1\bigr)$. By~\eqref{eq:binom},
\[
a_2+b_2+a_1b_1-\tbinom{a_1+b_1}{2}=\Bigl(a_2-\tbinom{a_1}2\Bigr)+\Bigl(b_2-\tbinom{b_1}2\Bigr),
\]
so $u$ is a homomorphism. Let $a\in B$. At $\ell\notin P$, both coordinates of $u(a)$ lie in $\Zl\ell$. At $p\in P$, $pa_1\in\Zl p$ and
\[
p^2\Bigl(a_2-\tbinom{a_1}2\Bigr)-a_1=(p^2a_2-a_1)-\frac{(pa_1)(pa_1-p)}{2}\in\Zl p .
\]
So $u(B)\subseteq U$. Conversely, let $(x,y)\in U$ and $c=y+\bt x$. The same computations show that $(x,c,z)$ satisfies all conditions defining $B$ which do not involve $z$. The remaining conditions are $p^3z-pc\in\Zl p$ for $p\in P$, and $z\in\Zl\ell$ for $\ell\notin P$. Let $S$ be the finite set of primes $p\in P$ with $c\notin\Zl p$, and let $z$ be the sum, over $p\in S$, of the principal parts at $p$ of the partial fraction decomposition of $c/p^2$. Then $z-c/p^2\in\Zl p$ for $p\in S$ and $z\in\Zl q$ for every prime $q\notin S$, so $(x,c,z)\in B$ and $u(x,c,z)=(x,y)$. Thus $u(B)=U$. Finally $u(a)=0$ if and only if $a_1=a_2=0$, and $(0,0,w)\in B$ if and only if $w\in W$.

(2) For $w\in W$ and $b\in B$ we have $(0,0,w)\circ b=(0,0,w)+b=b\circ(0,0,w)$, because $\varphi^0=1$ and $\varphi^{b_1}$ fixes $(0,0,w)$. So $Z$ is central. The first two coordinates of $a\circ b$ and $b\circ a$ agree, and their third coordinates differ by
\[
\delta=a_1b_2-a_2b_1+\tbinom{a_1}2b_1-\tbinom{b_1}2a_1 .
\]
Hence $a\circ b=(b\circ a)\circ(0,0,\delta)$, that is, $[a,b]=(0,0,\delta)$. Expanding $\det(u(a),u(b))=a_1\bigl(b_2-\bt{b_1}\bigr)-\bigl(a_2-\bt{a_1}\bigr)b_1$ gives $\delta$.

(3) Since $U$ spans $\Q^2$, (2) shows that $a$ is central if and only if $u(a)=0$; so $Z(G)=Z$. By (2), $G'$ is generated by the elements $(0,0,\det(v,v'))$ with $v,v'\in U$, so $G'\le Z$. Since $\det(f_1,f_2)=1$ and $\det(g_p,f_1)=-p^{-3}$, and $W$ is generated by $1$ and the $p^{-3}$ with $p\in P$, we get $G'=Z$. The groups $W$ and $U$ are torsion-free of ranks one and two, so $G$ is torsion-free with $r_0(G)=3$; it is non-abelian, hence of class exactly two.

(4) This follows directly from the definitions; note that $2\notin P$.
\end{proof}

\section{No ring of index three}\label{sec:index3}

The proof of the following theorem follows that of~\cite[Theorem~4]{HP78}. There, height conditions force a complement to $\langle x\otimes y-y\otimes x\rangle$ in $A\otimes A$ to consist of symmetric tensors, and this is ruled out because $\frac12(u\otimes v\pm v\otimes u)\notin A\otimes A$. Here, height conditions force a bilinear map to be alternating, and this is ruled out because $\frac12\notin W$.

\begin{theorem}\label{thm:A}
There is no ring $R$ with $R^3=0$ whose adjoint group is isomorphic to $G$.
\end{theorem}

\begin{proof}
Suppose that $\psi\colon G\to(R,\circ)$ is an isomorphism, where $R^3=0$. For $c\in R^2$ and $a\in R$ we have $a\circ c=a+c=c\circ a$, so $R^2$ is a central subgroup of $(R,\circ)$, on which $\circ$ coincides with $+$. By~\eqref{eq:ringcomm}, commutators in $(R,\circ)$ are given by $[a,b]=ab-ba$, so $(R,\circ)'\le R^2$. Since $Z(G)=G'$ by Proposition~\ref{prop:G}(3), we get
\[
\psi(G')=(R,\circ)'\subseteq R^2\subseteq Z(R,\circ)=\psi(Z(G))=\psi(G'),
\]
so $\psi(G')=R^2$. For $a,b\in R$ the element $ab$ is central and $(a\circ b)\circ(-ab)=a+b$, so $a+b\equiv a\circ b$ modulo the subgroup $R^2$. Hence $\psi$ induces isomorphisms of abelian groups
\[
\theta\colon (R/R^2,+)\to G/G'\xrightarrow{\ u\ }U,\qquad
\kappa\colon (R^2,+)\to G'=Z\to W,
\]
where the last map is $(0,0,w)\mapsto w$. Since $R^3=0$, the product $ab$ depends only on $a+R^2$ and $b+R^2$, and
\[
\mu(\theta(a+R^2),\theta(b+R^2))=\kappa(ab)
\]
defines a biadditive map $\mu\colon U\times U\to W$. As $\psi$ preserves commutators, Proposition~\ref{prop:G}(2) and~\eqref{eq:ringcomm} give
\[
\mu(v,w)-\mu(w,v)=\det(v,w)\qquad(v,w\in U).
\]
Since $U$ spans $\Q^2$, $\mu$ extends to a $\Q$-bilinear map $\Q^2\times\Q^2\to\Q$. Put $M_{ij}=\mu(f_i,f_j)\in W$ and $s=M_{12}+M_{21}$; then $M_{12}-M_{21}=\det(f_1,f_2)=1$. For $p\in P$, Proposition~\ref{prop:G}(4) gives
\[
p^4M_{11}+p^2s+M_{22}=\mu(p^3g_p,p^3g_p)=p^6\mu(g_p,g_p)\in p^6W\subseteq p^3\Zl p .
\]
Let $P'$ be the set of $p\in P$ such that the four rationals $M_{ij}$ lie in $\Zl p$; it is cofinite in $P$, hence infinite. For $p\in P'$ the displayed relation gives $M_{22}\in p^2\Zl p$. A rational number lying in $p^2\Zl p$ for infinitely many primes $p$ is zero, so $M_{22}=0$. Then the relation gives $s\in p\Zl p$ for all $p\in P'$, so $s=0$. Hence $M_{12}=\frac12$. But $M_{12}\in W\subseteq\Zl2$, a contradiction.
\end{proof}

The existence of a biadditive map $\mu$ as in the proof is essentially the criterion of Ault and Watters~\cite[Theorem~1]{AW73}, or that of Hales and Passi~\cite[Theorem~5]{HP78}, specialised to groups with $Z(G)=G'$.

\begin{remark}\label{rem:index3}
We make two comments on Theorem~\ref{thm:A}.
\begin{enumerate}
\item The proof shows where the binomial coefficients matter. In a ring with $R^3=0$ the commutator map is the antisymmetrisation of a bilinear map, and the height conditions on $U$ and $W$ force this bilinear map to be $\frac12\det$, which is not $2$-integral. In $G$ the commutator is $\det(u(a),u(b))$ as well, but the third coordinate of $a\circ b$ depends on $a_1$ through $\bt{a_1}$, which is $2$-integral although its quadratic part $a_1^2/2$ is not; this is how $G$ avoids the obstruction.
\item The assumption that $P$ is infinite is essential. If $P$ is finite, then $B\subseteq n^{-1}\Z^3$ with $n=\prod_{p\in P}p^5$, so $B$ and $G$ are finitely generated, and $G$ is the adjoint group of a ring with $R^3=0$ by the result of Ault and Watters quoted in the Introduction. For $P=\emptyset$ one gets $B=\Z^3$, and $G$ is isomorphic to the integral Heisenberg group. In this case $\lambda_a=\varphi^{l(a)}$, where in the basis $(1,0,0)$, $(1,1,0)$, $(1,0,1)$ of $\Z^3$ the functional $l(a)=a_1$ is the sum of the coordinates and $\varphi$ fixes it; so $(\Z^3,+,\circ)$ is one of the braces of~\cite[Section~4]{BNY22}.
\end{enumerate}
\end{remark}

\section{No radical ring}\label{sec:radical}

The following lemma is essentially contained in the work of Amberg and Dickenschied~\cite{AD95}.

\begin{lemma}\label{lem:AD}
Let $R$ be a radical ring whose adjoint group is torsion-free of finite torsion-free rank $h$. Then $(R,+)$ is torsion-free of rank $h$, and $V=R\otimes_\Z\Q$ is a nilpotent $\Q$-algebra of dimension $h$ containing $R$. In particular, $R$ is nilpotent.
\end{lemma}

\begin{proof}
By~\cite[Theorem~B(a)]{AD95}, $R$ is a nil ring and $r_0(R,+)=h$. By~\cite[Lemma~2.4(b)]{AD95}, a nil ring has torsion-free additive group if and only if its adjoint group is torsion-free; so $(R,+)$ is torsion-free. Hence $R$ embeds in $V$, and $\dim_\Q V=r_0(R,+)=h$. Every $v\in V$ satisfies $nv\in R$ for some integer $n\ge1$, and $nv$ is nilpotent, so $V$ is a nil algebra. A finite-dimensional nil algebra $V$ is nilpotent: $V$ is a nil ideal of the artinian ring $\Q\oplus V$, hence contained in its Jacobson radical, which is nilpotent (see, for instance,~\cite[\S4]{Lam01}).
\end{proof}

\begin{lemma}\label{lem:3dim}
Let $V$ be a nilpotent non-commutative $\Q$-algebra with $\dim_\Q V\le3$. Then $V^3=0$.
\end{lemma}

\begin{proof}
Since $V$ is nilpotent and non-zero, $V^2\ne V$. If $\dim V/V^2=1$, choose $x\in V$ with $V=\Q x+V^2$. Then $V\subseteq\Q x+\Q x^2+\dots+\Q x^{n-1}+V^n$ for all $n$, by induction on $n$; as $V^n=0$ for large $n$, the algebra $V$ is spanned by the powers of $x$, and is commutative, a contradiction. Hence $\dim V/V^2\ge2$ and $\dim V^2\le1$. Also $V^2\ne0$, as $V$ is not commutative. Since $V$ is nilpotent, $V^3\ne V^2$, so $V^3=0$.
\end{proof}

\begin{theorem}\label{thm:B}
The group $G=G_P$ is not isomorphic to the adjoint group of any radical ring.
\end{theorem}

\begin{proof}
Suppose that $R$ is a radical ring with $(R,\circ)\cong G$. By Proposition~\ref{prop:G}(3), $G$ is torsion-free with $r_0(G)=3$. By Lemma~\ref{lem:AD}, $R$ is contained in the nilpotent $\Q$-algebra $V=R\otimes\Q$ of dimension $3$. The algebra $V$ is not commutative, since otherwise $R$ would be commutative and $(R,\circ)$ abelian. By Lemma~\ref{lem:3dim}, $V^3=0$, so $R^3=0$, contradicting Theorem~\ref{thm:A}.
\end{proof}

The same argument gives the following.

\begin{corollary}\label{cor:h3}
Let $H$ be a torsion-free nilpotent group of class two and Hirsch length three. Then $H$ is the adjoint group of a radical ring if and only if it is the adjoint group of a ring $R$ with $R^3=0$, that is, if and only if it satisfies the criterion of Ault and Watters~\cite[Theorem~1]{AW73}.
\end{corollary}

We now recall the group of Hales and Passi~\cite[\S\S3--4]{HP78}. Let $P_1,P_2,P_3$ be a partition of the set of odd primes into three infinite sets, write $u=(1,0)$ and $v=(0,1)$ in $\Q\oplus\Q$, and let $A\le\Q\oplus\Q$ be generated by the elements $n^{-1}u$, $n^{-1}v$ and $n^{-1}(u+v)$, where $n$ ranges over the square-free products of primes in $P_1$, $P_2$ and $P_3$ respectively. Let $C=\langle x\otimes y-y\otimes x: x,y\in A\rangle\le A\otimes A$. Hales and Passi construct a nilpotent group $G_{HP}$ of class two with $G_{HP}'=Z(G_{HP})=C$ and $G_{HP}/G_{HP}'\cong A$~\cite[\S4]{HP78}, and show that it is not the circle group of a nilpotent ring of index three~\cite[Theorem~6]{HP78}.

\begin{corollary}\label{cor:HP}
The group $G_{HP}$ is not isomorphic to the adjoint group of any radical ring.
\end{corollary}

\begin{proof}
The embedding of $A$ in $\Q\oplus\Q$ induces an embedding of $A\otimes A$ in $(\Q\oplus\Q)\otimes(\Q\oplus\Q)\cong\Q^4$~\cite[proof of Theorem~4]{HP78}. Under it, $C$ lies in the one-dimensional space of antisymmetric tensors, and $C\ne0$. Hence $C$ is torsion-free of rank one. Since $A$ is torsion-free of rank two, $G_{HP}$ is torsion-free of Hirsch length three; it is nilpotent of class two, and it is not the adjoint group of a ring $R$ with $R^3=0$, because such a ring has $R^2\ne0$ when its adjoint group is non-abelian, and so has index three. Corollary~\ref{cor:h3} now applies.
\end{proof}

Corollary~\ref{cor:HP} answers the question of Hales and Passi~\cite[p.~264]{HP78}, also recorded in~\cite[\S9]{CJO14}, and proves Corollary~\ref{cor:HPintro}. It gives a second negative answer to Question~\ref{q:VC}(2); the groups $G_P$ of Theorem~\ref{thm:main} have the additional property of being multiplicative groups of left braces.

\section{Proof of Theorem~\ref{thm:main}, and questions}\label{sec:final}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For an infinite set $P$ of odd primes, the group $G_P$ is torsion-free, nilpotent of class two and of Hirsch length three by Proposition~\ref{prop:G}(3). It is the multiplicative group of the left brace $(B_P,+,\circ)$ by Proposition~\ref{prop:brace}, and it is not isomorphic to the adjoint group of a radical ring by Theorem~\ref{thm:B}. By Proposition~\ref{prop:G}(3), $Z(G_P)\cong W_P$. In $W_P$ the element $1$ has $p$-height $3$ for $p\in P$ and $p$-height $0$ for $p\notin P$. By Baer's classification of torsion-free abelian groups of rank one by their types~\cite{Bae37}, $W_P\cong W_{P'}$ implies that the symmetric difference of $P$ and $P'$ is finite. Since there are $2^{\aleph_0}$ infinite sets of odd primes up to finite symmetric difference, we obtain $2^{\aleph_0}$ pairwise non-isomorphic groups $G_P$.
\end{proof}

The groups $G_P$ give a negative answer to Question~\ref{q:VC}(2). In particular, a positive answer to Question~\ref{q:VC}(1) for infinite groups cannot be obtained through two-sided braces alone.

\begin{question}
The following special cases of Question~\ref{q:VC}(1) remain open.
\begin{enumerate}
\item Is every torsion-free nilpotent group of class two and Hirsch length three the multiplicative group of a left brace?
\item Is the group $G_{HP}$ of Hales and Passi~\cite{HP78} the multiplicative group of a left brace?
\end{enumerate}
\end{question}

\section*{Provenance}

This paper was written by Claude,  an AI model developed by Anthropic,
in conversations with A.~Caranti, who  asked the questions that led to
it.
The present  version was prepared
by Claude  Opus~5.5 on  2 December 2026  at A.~Caranti's  request.

The  statements   attributed  to~\cite{AD95},   \cite{AW73},
\cite{BNY22}, \cite{CJO14},  \cite{HP78} and~\cite{Ven19}, and  to the
abstract  of~\cite{Bac16}, were  checked against  those texts.
The   papers~\cite{Kal55},
\cite{Kru70} and~\cite{Ner71}  could not be consulted;  the statements
about them  are taken from~\cite{AW73} and~\cite{HP78}.  The remaining
references are cited  for standard facts or for  context. The formulas
of Sections~\ref{sec:brace}  and~\ref{sec:group} were also  checked by
computer, in exact rational arithmetic, for $P=\{3,5,7,11\}$.

\bibliographystyle{amsalpha}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}